\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx}

\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={The sharp reverse Loomis--Whitney bound for four-polytopes with at most six facets},
  pdfauthor={Yiheng Fang}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\numberwithin{equation}{section}
\newcommand{\vol}{V_4}
\newcommand{\one}{\mathbf{1}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\tr}{\operatorname{tr}}

\title{The sharp reverse Loomis--Whitney bound for four-polytopes with at most six facets}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
The reverse Loomis--Whitney problem asks how small a product of
projection volumes can be made by choosing an orthonormal frame.
Every full-dimensional four-polytope with
at most six facets has a frame in which the product of its four
three-dimensional projection volumes is at most 32 times the cube of its
volume. The inequality is strict for six facets, and affine images of a
simplex show sharpness. Normalized facet slacks turn a projection-body
determinant into the volume of a linear image of a simplex section.
For six distinct binary columns, the cofactors of the image map yield
a quantitative gap through an exponential density and a finite exact
coefficient calculation. The unrestricted four-dimensional problem reduces
to a volume bound for polytopes with seven through fourteen facets whose
facet centroids are vertices of a contained cube.
\end{abstract}

\vspace{4pt}
{\small
}

\section{Introduction}

How small can the product of the coordinate projection volumes of a
convex body \(K\subset\R^d\) be made by rotating the frame?
Write \(V_j\) for \(j\)-dimensional Euclidean volume and \(K|u^\perp\)
for orthogonal projection. Put
\[
  \Lambda(K)=\frac{V_d(K)^{d-1}}
    {\min_{(u_i)}\prod_{i=1}^d V_{d-1}(K|u_i^\perp)},
  \qquad
  \lambda(d)=\inf_K\Lambda(K),
\]
with the minimum over orthonormal bases and the infimum over convex
bodies with interior. Let \(D(Z)\) be the largest absolute determinant of
\(d\) columns from \(Z\). The projection body \(\Pi K\) is origin-symmetric
with support function \(h_{\Pi K}\) given by the projection volumes on
unit vectors. Put \(F_d(K)=D(\Pi K)/V_d(K)^{d-1}\).

\begin{theorem}\label{thm:sharp}
Every full-dimensional four-polytope \(P\) with at most six facets
satisfies \(F_4(P)\le 32\) and \(\Lambda(P)\ge 1/32\).
Both inequalities are strict when \(P\) has six facets.
Every four-simplex has \(F_4=32\), and the infimum of \(\Lambda\)
over four-simplices is \(1/32\).
\end{theorem}

Campi, Gritzmann, and Gronchi \cite[\S3 and Theorem~3]{campi} studied
\(\Lambda\) and bounded it for individual four-simplices. Five facets
force a four-polytope to be a simplex, so six facets give the first test
beyond the simplex. The simplex constant comes from the
classical maximum determinant of a \(4\times4\) binary matrix
\cite{hkl}. The new estimate controls how the additional facet
affects that determinant after passage to a section of a simplex.
Dirksen's formula \cite{dirksen} gives the intrinsic section volume.
The image also depends on the Jacobian of its binary map, which brings in
the cofactors. Feng, Hu, Liu, and Xu \cite[Propositions~4.1--4.2]{feng}
use a related reconstruction for the volume of the projection body.
Here the four selected points of that body lead to a determinant, and
the key estimate is the six-column inequality in
Theorem~\ref{thm:sections}.

For \(m\ge5\), let \(\Delta_{m-1}=\{z\in[0,\infty)^m:\one^Tz=1\}\).
For an affine four-plane \(L\subset\{\one^Tz=1\}\) meeting the strictly
positive orthant, write \(\Sigma(L)=L\cap\Delta_{m-1}\).

\begin{theorem}\label{thm:sections}
Let \(B\) be a \(4\times m\) matrix with columns in \([0,1]^4\).
For \(m\le6\), the maximum of \(\vol(B\Sigma(L))\) is \(1/8\).
If \(m=6\) and the columns of \(B\) are distinct and binary, then
every \(p\in\Sigma(L)\) with positive coordinates satisfies
\[
  24\vol(B\Sigma(L))\le 3-\tfrac12\min_i p_i.
\]
\end{theorem}

Let \(\mathcal C\) be the class of full-dimensional four-polytopes with
at most fourteen facets that contain \([-1,1]^4\) and have every facet
centroid in \(\{-1,1\}^4\).

\begin{theorem}\label{thm:global}
The following maxima exist:
\begin{equation}\label{eq:global}
  \frac{1}{\lambda(4)}
  =\max_K F_4(K)
  =\frac1{16}\max_{P\in\mathcal C}\vol(P)
  =256\max_{m,L,B}\vol(B\Sigma(L)).
\end{equation}
In the last maximum \(m,L,B\) satisfy the conditions above, and
some maximizer has \(m\le14\) and binary \(B\).
The largest volume in \(\mathcal C\) with at most six facets is \(512\),
and every six-facet member has smaller volume.
Consequently \(\lambda(4)=1/32\) if and only if
\(\vol(P)\le512\) for every \(P\in\mathcal C\) with seven through
fourteen facets.
\end{theorem}

Affine images of a simplex give the global upper bound
\(\lambda(4)\le1/32\). The volume bound in the last sentence of
Theorem~\ref{thm:global} is the remaining open condition for equality.
The proof first recovers the affine infimum of \(\Lambda\) from \(D\),
then uses normalized facet slacks to express \(F_4\) by a simplex-section
image. The six-column estimate follows by sorting the magnitudes in the
section equation and checking the coefficients of finitely many
polynomials in the successive gaps. Finally, variations of an
unrestricted maximizer bound its number of facets and locate their
centroids on the cube.

\section{Optimizing over affine images}\label{sec:affine}

For a compact convex set \(Z\), we write \(h_Z(u)=\max_{z\in Z}u\cdot z\)
for its support function.

\begin{lemma}\label{lem:affine}
For every convex body \(K\subset\R^d\), \(F_d\) is affine invariant and
\begin{equation}\label{eq:affine}
  \inf_{A\in\GL(d,\R)}\Lambda(AK)=\frac{1}{F_d(K)}.
\end{equation}
\end{lemma}

\begin{proof}
For an origin-symmetric convex body \(Z\), write
\(m(Z)=\min_{(u_i)}\prod_i h_Z(u_i)\).
To see that \(m(Z)\le D(Z)\), choose \(z\in Z\) of largest norm and put
\(u=z/\|z\|\). For \(Z'=Z|u^\perp\), adjoining \(u\) to a minimizing
basis gives \(m(Z)\le \|z\|m(Z')\).
Lifting a determinant-maximizing tuple of \(Z'\) to \(Z\) and adjoining
\(z\) gives \(D(Z)\ge\|z\|D(Z')\). Induction from dimension one
proves the bound.

Choose a maximizing tuple \(z_i\) of \(Z\). Reverse-order
Gram--Schmidt gives an orthonormal basis \(v_i\) with
\(z_i\in\operatorname{span}(v_i,\ldots,v_d)\) and
\(\alpha_i=v_i\cdot z_i>0\), so \(\prod_i\alpha_i=D(Z)\).
Set \(S_tv_i=s_iv_i\), where \(s_i=t^{i-1}\) and \(0<t<1\).
Choose concentric balls of radii \(r,R>0\) centered at zero with
\(r\mathbb B^d\subset Z\subset R\mathbb B^d\), where \(\mathbb B^d\)
is the unit ball. Take a minimizing frame \(u_i\) for \(m(S_tZ)\) and
order \(q_i=h_Z(S_tu_i)\) decreasingly. The squared lengths of the
projections of the \(u_i\) onto \(\operatorname{span}(v_1,\ldots,v_k)\)
sum to \(k\). Some \(u_i\) with \(i\ge k\) thus has projection length
at least \(1/\sqrt d\), giving \(q_k\ge r s_k/\sqrt d\).
Comparison with the frame \(v_i\) gives
\(\prod_i q_i\le R^d\prod_i s_i\), so \(q_i\le C s_i\) with
\(C=R^d(\sqrt d/r)^{d-1}\).

Set \(U_{ji}=v_j\cdot u_i\).
Since \(r\|S_tu_i\|\le q_i\), one has \(|U_{ji}|\le (C/r)t\)
for \(j<i\). At each cut of the orthogonal matrix \(U\), the two
off-diagonal blocks have the same sum of squared entries, by summing
the squared norms of the initial rows and columns. Hence all
off-diagonal entries are \(O(t)\) and \(|U_{ii}|\to1\).
By symmetry of \(Z\) and the triangular form of \(z_i\),
\[
  q_i/s_i\ge |z_i\cdot S_tu_i|/s_i
       \ge \alpha_i|U_{ii}|-t\sum_{j>i}|v_j\cdot z_i|.
\]
The lower limit of \(m(S_tZ)/\det S_t\) is at least \(D(Z)\).
The upper bound follows from \(m(S_tZ)\le D(S_tZ)=\det(S_t)D(Z)\).

The volume increment \(V_d(K+[0,w])-V_d(K)=h_{\Pi K}(w)\)
follows by integrating fibers parallel to \(w\). Changing variables
gives \(\Pi(AK)=|\det A|A^{-T}\Pi K\), which proves affine
invariance of \(F_d\) since translations preserve the volumes.
The bound \(m(\Pi(AK))\le D(\Pi(AK))\) gives
\(\Lambda(AK)\ge1/F_d(K)\).
With \(Z=\Pi K\) and \(A=S_t^{-1}\), the covariance identity gives
\(\Lambda(AK)=V_d(K)^{d-1}\det(S_t)/m(S_tZ)\).
The limit proves \eqref{eq:affine}.
\end{proof}

\section{Facet slacks and section images}\label{sec:slacks}

For a full-dimensional four-polytope \(P\), let \(a_i\) be its
outward unit facet normals multiplied by the respective facet areas,
and let \(g_i\) be the facet centroids. The divergence theorem gives
\begin{equation}\label{eq:balance}
  \sum_i a_i=0,\qquad
  \sum_i a_i g_i^T=\vol(P)I_4,\qquad
  \sum_i h_P(a_i)=4\vol(P).
\end{equation}
The last identity is the trace of the second. The facet projection
formula \cite[\S2]{campi} gives the Minkowski sum
\begin{equation}\label{eq:segments}
  \Pi P=\sum_i[-a_i/2,a_i/2]=\sum_i[0,a_i],
\end{equation}
where the second equality uses balance. Multilinearity lets us take a
determinant-maximizing tuple of endpoint sums. Write its matrix as
\(Z=\sum_i a_i b_i^T\), with \(b_i\in\{0,1\}^4\).

\begin{lemma}\label{lem:slack}
For a four-polytope \(P\) with \(m\) facets there are \(L,B\) as in
Theorem~\ref{thm:sections}, with \(B\) binary, such that \(P\) is
affinely isomorphic to \(B\Sigma(L)\) and
\begin{equation}\label{eq:slack}
  256\vol(B\Sigma(L))=F_4(P).
\end{equation}
Conversely, for every \(m,L,B\) as in \eqref{eq:global} there is a
four-polytope \(R\) with
\[
  256\vol(B\Sigma(L))\le F_4(R).
\]
\end{lemma}

\begin{proof}
Set \(\nu=\vol(P)\) and
\(p_i(x)=(h_P(a_i)-a_i\cdot x)/(4\nu)\).
By \eqref{eq:balance} the coordinates sum to one, and they are
strictly positive in the interior. Their nonnegativity describes \(P\).
The \(a_i\) span \(\R^4\), since otherwise \(P\) would contain a line.
Thus \(p\) is an affine isomorphism onto \(L=p(\R^4)\), with
\(p(P)=\Sigma(L)\). For the matrix \(B\) with columns \(b_i\) as
above, the linear part of \(Bp\) is \(-Z^T/(4\nu)\), giving
\eqref{eq:slack} and the claimed isomorphism.

For the converse, choose an affine isomorphism \(q:\R^4\to L\)
and write \(Q=q^{-1}(\Sigma(L))\). This is a compact four-polytope
with interior by the positive-point assumption on \(L\).
Varying a single column of \(B\) changes the linear part of \(Bq\)
by a rank-one matrix, so its determinant is affine in that column.
The volume of \(Bq(Q)\) is \(\vol(Q)\) times the absolute determinant.
Convexity permits choosing a cube vertex for the column without
decreasing volume. Do this for each column to obtain a binary matrix.

For this binary matrix, set \(\nu=\vol(Q)\) and write
\(q_i(x)=\gamma_i-a_i\cdot x/(4\nu)\). Then
\(\sum_i\gamma_i=1\), \(\sum_i a_i=0\), and the \(a_i\) span.
Minkowski's existence theorem \cite[Theorem~2]{klain}
gives a polytope \(R\) with these area vectors after dropping zeros
and adding positively parallel vectors. From \(q_i\ge0\) on \(Q\)
we get \(h_Q(a_i)\le4\nu\gamma_i\). The first mixed-volume
formula and inequality \cite[eq.~(5) and Theorem~10]{klain} yield
\[
  4\vol(R)^{3/4}\nu^{1/4}\le\sum_i h_Q(a_i)\le4\nu,
\]
so \(\vol(R)\le\nu\). Merging positively parallel segments
preserves their sum in \eqref{eq:segments}.
Thus the columns of \(Z=\sum_i a_i b_i^T\) belong to \(\Pi R\).
Taking the determinant of the linear part of \(Bq\) gives
\(256\vol(B\Sigma(L))=|\det Z|/\nu^3\le F_4(R)\) for the
binary choice, hence also the bound for the original matrix.
\end{proof}

\section{The sharp bound for at most six facets}\label{sec:six}

\subsection{The cofactor inequality}\label{sec:cofactor}
Suppose \(m=6\), the columns \(b_i\) of \(B\) are distinct and
binary, and \(p\in\Sigma(L)\) has positive coordinates.
Write \(L=\{z:\one^Tz=1,\ h\cdot z=0\}\) for a nonzero
\(h\in\R^6\), obtained by annihilating the linear span of \(L\).
Since \(h\cdot p=0\), both signs occur in \(h\).
Let \(c_i\) be \((-1)^{i-1}\) times the determinant of the
matrix formed by placing \(\one^T\) above \(B\) and deleting
column \(i\).
For \(E=(E_1,\ldots,E_6)\) with independent exponential
coordinates of mean one, denote by \(f(0)\) the density of
\(h\cdot E\) at zero. This density is continuous, since an
opposite-sign pair has a bounded continuous density and the
remaining terms are independent.

The intrinsic volume formula of Dirksen \cite{dirksen} gives
\(24\vol(\Sigma(L))=\Gamma f(0)\), where
\(\Gamma=(6\|h\|^2-(\one\cdot h)^2)^{1/2}\).
Indeed, the integral of \(\exp(-\one\cdot x)\) over the
nonnegative cone in \(\ker h^T\) is \(\|h\|f(0)\) by
orthogonal slicing. The slice integral is continuous at zero by
dominated convergence on \(\ker h^T\). Each coordinate cuts a
null hyperplane there since \(p>0\), and on the nonnegative
orthant \(e^{-\one\cdot x}\le e^{-\|x\|}\), which gives an
integrable bound for bounded transverse shifts.
Within \(\ker h^T\), the gradient of \(\one\cdot x\) has
norm \(\Gamma/\|h\|\). The section at height
\(\one\cdot x=t>0\) is \(t\Sigma(L)\), and integrating
\(e^{-t}t^4\) gives \(24\).
In an orthonormal basis beginning with two vectors spanning
\(\operatorname{span}(\one,h)\), the first two rows of
\((\one^T;h^T;B)\) determine a block of absolute determinant
\(\Gamma\). The remaining diagonal block is \(B\) on the direction
space of \(L\), with Jacobian \(|c\cdot h|/\Gamma\) also
when the restriction is singular. Thus
\begin{equation}\label{eq:density}
  24\vol(B\Sigma(L))=|c\cdot h|f(0).
\end{equation}

Let \(A_0=\max_i|h_i|\), choose an index \(i_0\) with
\(|h_{i_0}|=A_0\), and let \(B_0\) be the largest magnitude
with sign opposite to \(h_{i_0}\). The identity \(h\cdot p=0\)
implies \(A_0p_{i_0}\le B_0(1-p_{i_0})\), so
\(B_0/A_0\ge\min_i p_i\). We prove the bound
\begin{equation}\label{eq:cofactor}
  |c\cdot h|f(0)\le 3-\frac{B_0}{2A_0}.
\end{equation}
Table~\ref{tab:profiles} gives the possible cofactor profiles and
shows that \(|c_i|\le2\) except possibly for one entry of
magnitude 3. If one sign occurs only once, write \(a\) for
its magnitude and \(b_1,\ldots,b_q\) for the opposite magnitudes.
Conditioning on the sum of the opposite terms gives
\[
  f(0)=a^{-1}\prod_{j=1}^q (1+b_j/a)^{-1}
       \le (a+\textstyle\sum_j b_j)^{-1}.
\]
With \(S=\sum_{i\ne i_0}|h_i|\), the profile bound gives
\(|c\cdot h|\le2(A_0+S)+A_0\). The resulting gap from 3 is
at least \(S/(A_0+S)\). Since \(S\ge B_0\) and \(A_0\ge B_0\),
this is at least \(B_0/(A_0+B_0)\ge B_0/(2A_0)\).

Now suppose each sign occurs at least twice. Sort the \(k\) nonzero
magnitudes \(r_0\ge\cdots\ge r_{k-1}>0\), putting \(i_0\) first.
Let \(\epsilon_i\) be the signs in this order, and let \(A,C\) be
the increasing lists of indices for the positive and negative
signs, respectively. Let \(j_0\) be the first index where the
sign differs from \(\epsilon_0\). Thus \(r_0=A_0\) and \(r_{j_0}=B_0\).
Represent the cofactor vector by a sorted profile \(c\), up to
permutation and overall sign. To maximize its scalar product with
the signed magnitudes, assign the largest \(|A|\) entries in decreasing
order along \(A\) and the smallest \(|C|\) entries in increasing
order along \(C\). Assign the remaining entries to zero terms.
This rearrangement follows by exchanging any inverted pair.
Write the resulting linear form as \(L_c=\sum_i \epsilon_i c_i^*r_i\).
The given sign word and its negation together bound the absolute
scalar product, since negating the word preserves \(f(0), A_0,B_0\).

For any nonempty \(A,C\) define \(D_{A,C}=\prod_{i\in A,j\in C}(r_i+r_j)\).
The zero density for the signed sum indexed by \(A,C\) is
\(N_{A,C}/D_{A,C}\), with singleton bases
\(N_{\{i\},C}=r_i^{|C|-1}\) and \(N_{A,\{j\}}=r_j^{|A|-1}\)
by the conditioning formula. For \(|A|,|C|\ge2\), choose
\(i\in A,j\in C\) and use the recursion
\begin{equation}\label{eq:recurrence}
\begin{split}
N_{A,C}={}&r_i N_{A,C\setminus\{j\}}
              \prod_{\ell\in A\setminus\{i\}}(r_\ell+r_j)\\
          &+r_j N_{A\setminus\{i\},C}
              \prod_{\ell\in C\setminus\{j\}}(r_i+r_\ell).
\end{split}
\end{equation}
In fact, convolution gives the density of \(r_iE_i-r_jE_j\)
as \(e^{-x/r_i}/(r_i+r_j)\) for \(x\ge0\) and
\(e^{x/r_j}/(r_i+r_j)\) for \(x\le0\). Its law is the mixture of
\(r_iE_i\) and \(-r_jE_j\) with weights \(r_i/(r_i+r_j)\) and
\(r_j/(r_i+r_j)\). Convolving both components with the remaining
terms and putting the zero densities over the common denominator
\(D_{A,C}\) gives \eqref{eq:recurrence}.
For \(D=D_{A,C}\) and \(N=N_{A,C}\), the coefficient calculation
below proves
\begin{equation}\label{eq:polynomial}
  2r_0(3D-L_cN)-r_{j_0}D\ge0.
\end{equation}
Division by \(2r_0D>0\) and the rearrangement bound give
\eqref{eq:cofactor}. If the cofactor vector vanishes, the same
inequality is immediate since \(B_0\le A_0\).
Equation~\eqref{eq:density} and \(B_0/A_0\ge\min_i p_i\) now
give the quantitative statement of Theorem~\ref{thm:sections}.

\subsection{Exact coefficient calculation}\label{sec:certificate}
Enumerate the \(\binom{16}{6}=8008\) six-element subsets of
\(\{0,1\}^4\), in each case forming the matrix with rows
\((1,b_i^T)\) in lexicographic order. Compute the cofactor vector
by deleting each row in turn and multiplying its minor by
\((-1)^{i-1}\). The profile is the lexicographically larger of
the two sorted lists of its entries and their negatives.
Permuting the six rows only permutes the cofactor entries and
possibly changes their overall sign. Laplace expansion gives
the counts in Table~\ref{tab:profiles}.

\begin{table}[ht]
\centering
\begin{tabular}{lr}
\hline
Cofactor profile & Count\\
\hline
\((0,0,0,0,0,0)\)     & \(600\)\\
\((-2,-2,-1,1,1,3)\)  & \(96\)\\
\((-2,-2,0,0,2,2)\)   & \(240\)\\
\((-2,-1,-1,-1,2,3)\) & \(64\)\\
\((-2,-1,-1,1,1,2)\)  & \(384\)\\
\((-1,-1,-1,-1,1,3)\) & \(16\)\\
\((-1,-1,-1,-1,2,2)\) & \(96\)\\
\((-1,-1,-1,0,1,2)\)  & \(1280\)\\
\((-1,-1,-1,1,1,1)\)  & \(432\)\\
\((-1,-1,0,0,1,1)\)   & \(4800\)\\
\hline
\end{tabular}
\caption{Cofactor profiles for six distinct binary columns.}
\label{tab:profiles}
\end{table}

For each of the nine nonzero profiles, take every sign word
of length \(k=4,5,6\) with at least two occurrences of each sign.
There are \(6,20,50\) words, respectively. Substitute
\(r_i=\sum_{\ell=i}^{k-1}X_\ell\) into the left side of
\eqref{eq:polynomial}. All ordered positive magnitudes are
covered by \(X_\ell=r_\ell-r_{\ell+1}\ge0\) for
\(\ell<k-1\) and \(X_{k-1}=r_{k-1}>0\). Equal magnitudes
are allowed, and zero magnitudes have already been omitted.
The singleton-sign estimate covers the smaller supports and
all remaining sign patterns.

The supplementary Python verifier carries out the following integer
calculation. Store coefficients by exponent vectors, taking missing
entries as zero. Start a product of linear factors with the constant
polynomial \(1\). To multiply a coefficient array \(u\) by
\(\sum_j \ell_j X_j\), add \(\ell_j u_\alpha\) to the entry
at \(\alpha+e_j\) for each \(\alpha,j\). Use the singleton
bases and \eqref{eq:recurrence}, choosing the last index in each
list at each recursive step. Form \(L_c\) with coefficient
\(\sum_{i=0}^j\epsilon_i c_i^*\) at \(X_j\), and sum or
subtract arrays according to \eqref{eq:polynomial}.
In each of the \(9(6+20+50)=684\) cases the resulting coefficients
are nonnegative. For the homogeneous degree \(d_0=|A||C|+1\),
there are \(\binom{d_0+k-1}{k-1}\) coefficient slots per case.
Across all cases there are \(920{,}671\) positive coefficients
and \(222{,}833\) zero coefficients, including the absent monomials.
Nonnegativity gives \eqref{eq:polynomial} on the entire domain
of the gaps.

\subsection{Sharpness and strictness}\label{sec:sharpness}
For unrestricted columns of \(B\) use the binary replacement
in Lemma~\ref{lem:slack}. If there are at most five distinct binary
columns, the image lies in their convex hull. For five affinely
independent vertices of \([0,1]^4\), reflect coordinates to send
the first vertex to zero. The other vertices give a binary
\(4\times4\) matrix \(U\). Border \(J_4-2U\) by a leading
row and column of ones, where \(J_4\) is the all-ones matrix.
Subtracting the first row from each subsequent row shows that
the bordered determinant has magnitude \(16|\det U|\).
Hadamard's bound gives \(16|\det U|\le 5^{5/2}<64\), hence
\(|\det U|\le3\) by integrality. The bound is attained by
\(C_0=J_4-I_4\), with eigenvalues \(3,-1,-1,-1\).
Thus the label simplex has volume at most \(3/24=1/8\).
Taking \(m=5\), the full simplex \(\Sigma(L)=\Delta_4\) and
the labels \(0,C_0e_1,\ldots,C_0e_4\) attains \(1/8\).
The distinct six-column case was proved above, completing
Theorem~\ref{thm:sections}.

By \eqref{eq:slack}, \(F_4(P)\le256/8=32\) for polytopes
with at most six facets. The slack image of a six-facet polytope
has positive volume and uses at least five distinct labels.
With six distinct labels the quantitative gap gives strictness.
With five labels, equality in the volume bound would force
the image to fill the label simplex. A proper closed convex
subset of a full-dimensional simplex has smaller volume,
since it misses a relative neighborhood of positive volume.
The isomorphism in Lemma~\ref{lem:slack} would then make \(P\)
a simplex, which has five facets.

Let \(T\) be the standard simplex with vertices \(0,e_1,\ldots,e_4\).
Its area vectors are \(\one/6\) and \(-e_i/6\) for \(1\le i\le4\).
Thus \eqref{eq:segments} gives
\[
  6\Pi T=\conv([0,1]^4\cup[-1,0]^4).
\]
By multilinearity and independent sign choices for the columns,
\(D(6\Pi T)\) is the largest absolute binary determinant,
which is 3 by the bordered calculation. As \(\vol(T)=1/24\),
this gives \(F_4(T)=3\cdot24^3/6^4=32\). All four-simplices
have this value by affine invariance. Lemma~\ref{lem:affine}
gives the inequalities for \(\Lambda\) and the sharp infimum
over affine simplex images. This proves Theorem~\ref{thm:sharp}.

\section{Unrestricted maximizers}\label{sec:extremal}

\subsection{Existence and cube contacts}\label{sec:contacts}
For a four-polytope \(P\), take \(a_i,b_i\) as in
Section~\ref{sec:slacks}. Group the area vectors by the sixteen
values of \(b_i\), replacing each group by its sum \(a_b\).
These vectors balance and span, since the four independent
columns of the maximizing determinant tuple are sums of them.
Discard zeros and merge positively parallel vectors.
Minkowski existence gives a four-polytope \(Q\) with these area
vectors and at most sixteen facets. By \eqref{eq:segments},
\(\Pi Q\subseteq\Pi P\), since each grouped segment is
contained in the sum of its constituent segments. The four
chosen endpoint sums still belong to \(\Pi Q\), so
\(D(\Pi Q)=D(\Pi P)\).
For any four-polytopes \(R,P\), with area vectors \(a_i(R)\)
for \(R\), Minkowski's first inequality and the mixed-volume
formula give
\begin{equation}\label{eq:mixed}
  4\vol(R)^{3/4}\vol(P)^{1/4}\le\sum_i h_P(a_i(R)),
\end{equation}
with equality only for homothetic bodies \cite{klain}.
For \(R=Q\), the right side is \(\sum_b h_P(a_b)\), at
most \(\sum_i h_P(a_i)=4\vol(P)\), by subadditivity.
Hence \(\vol(Q)\le\vol(P)\) and \(F_4(Q)\ge F_4(P)\).

At any convex body with interior, \(F_4\) is continuous
for the Hausdorff metric. Indeed, after
putting an origin-centered ball of radius \(r>0\) inside
the limit \(K\), an approximant within Hausdorff distance
\(\delta<r\) lies between \((1-\delta/r)K\) and
\((1+\delta/r)K\) by support function comparison.
These inclusions squeeze the volumes and the projection
support functions. Monotonicity and homogeneity of \(D\)
then give continuity. Approximation by polytopes and the
grouping argument reduce the supremum to at most sixteen facets.

In a maximizing sequence, normalize a largest inscribed
simplex to the standard simplex \(T\). Replacing \(e_i\)
by a point \(x\) of the normalized polytope gives relative
simplex volume \(|x_i|\). Hence the polytopes contain \(T\)
and lie in \([-1,1]^4\), and \(F_4\) is bounded by these
inclusions. List sixteen defining inequalities for each,
repeating inequalities if necessary, with unit normals.
After taking a subsequence the normals and offsets converge.
The limiting intersection contains \(T\).
Each of its points can be moved an arbitrarily small distance
toward an interior point of \(T\) to make all the limiting
inequalities strict. The moved point belongs to all sufficiently
late polytopes, so the limiting intersection also lies in the
cube. Every limit of points from the approximants satisfies
the limiting inequalities. Compactness of the cube now gives
Hausdorff convergence: any sequence witnessing failure of either
neighborhood inclusion would have a limit in the intersection,
which can be approximated by points satisfying the inequalities
strictly. Continuity gives a maximizing polytope.

Normalize such a maximizer \(P\) so that the maximizing tuple
is \((e_j)\). Indeed, a desired invertible map \(H\) on the
projection body is induced by \(|\det H|^{1/3}H^{-T}\)
on \(P\), by covariance. Choose binary memberships \(b_i\)
for the tuple and put \(s_i=2b_i-\one\) and \(\nu=\vol(P)\).
Replacing \(e_j\) by any \(z\in\Pi P\) produces determinant
\(z_j\), so the \(j\)-th selected endpoint sum maximizes the
\(j\)-th coordinate. Each segment contributes a maximizing
endpoint, and thus \(s_{ij}(a_i)_j=|(a_i)_j|\).

For any real \(\rho_i\) with \(\sum_i\rho_i a_i=0\), use
Minkowski existence to obtain \(P_t\) with area vectors
\((1+t\rho_i)a_i\) for small \(t\) of either sign.
The fixed memberships give columns of
\(I_4+tM\) in \(\Pi P_t\), where \(M=\sum_i\rho_i a_i b_i^T\).
By balance, \(\tr M=\frac12\sum_i\rho_i\|a_i\|_1\).
Maximality and \eqref{eq:mixed}, tested against \(P\), give
\begin{equation}\label{eq:perturb}
\begin{split}
 \det(I_4+tM)
   &\le \frac{\vol(P_t)^3}{\nu^3}\\
   &\le \left(1+\frac{t}{4\nu}\sum_i\rho_i h_P(a_i)\right)^4 .
\end{split}
\end{equation}
The outer expressions agree at zero. Differentiating those
two expressions gives \(\tr M=\nu^{-1}\sum_i\rho_i h_P(a_i)\).
The vector with entries \(h_P(a_i)-(\nu/2)\|a_i\|_1\) thus
annihilates the kernel of the matrix with columns \(a_i\).
It lies in that matrix's row space, so for some \(x_0\in\R^4\),
\begin{equation}\label{eq:contacts}
  h_P(a_i)=a_i\cdot x_0+(\nu/2)\|a_i\|_1.
\end{equation}
The facet inequalities imply \(x_0+(\nu/2)[-1,1]^4\subset P\)
and \(c_i=x_0+(\nu/2)s_i\) lies on facet \(i\).

If there were more than fourteen facets, the four balance
equations and the ten equations \(M+M^T=0\) would
admit a nonzero \(\rho\). For skew-symmetric \(M\),
\(\det(I_4+tM)\ge1\) for small \(t\), since it is positive
and its square is \(\det(I_4+t^2M^TM)\ge1\). The derivative
identity from \eqref{eq:perturb} makes its upper bound equal
to one. Equality in \eqref{eq:mixed} gives homothetic
polytopes of the same volume, so \(P_t\) is a translate
of \(P\). This contradicts the change in a facet area for
nonzero \(t\). Thus \(P\) has at most fourteen facets.

\subsection{Centroids and the remaining volume bound}\label{sec:centroids}
Fix a facet \(f\) of the maximizer, with unit normal \(n\),
and choose \(w\perp n\). Replace its inequality by
\((n+tw)\cdot(y-c_f)\le0\), holding the other inequalities
fixed, to obtain \(P(t)\).
The perturbed polytopes are uniformly bounded for small \(|t|\).
Otherwise normalizing a sequence of unbounded points by their
lengths and passing to a limit as \(t\to0\) gives a unit
recession direction of \(P\).
Identify the moving facet plane with the original one by a
rotation about \(c_f\) of angle \(O(|t|)\), and use the
identity on the unchanged planes. On the uniform bounding ball
the other inequalities in each plane change by \(O(|t|)\).
Each original facet has a relative-interior point with
positive slack in all other inequalities. Contractions
toward this point by a factor \(1-C|t|\), with \(C\) larger
than the perturbation bound divided by the minimum slack,
send the original facet into the identified perturbed face
and the perturbed face into the original facet. This follows
by linearity of the inequalities and the positive slack at
the contraction center. All facets therefore persist,
their areas differ by \(O(|t|)\), and their area vectors
satisfy \(a_i(t)=a_i+O(|t|)\).

In the coordinates \(y=c_f+\xi+\alpha n\), \(\xi\perp n\),
the threshold \(\alpha\le0\) becomes
\(\alpha\le-tw\cdot\xi\). For \(c_f+\xi\) in the relative
interior of \(f\), all other inequalities are strict near
\(\alpha=0\), so the fiber length changes by \(-tw\cdot\xi\).
For \(c_f+\xi\notin f\), another inequality is violated near
\(\alpha=0\), so the length stays fixed for sufficiently small \(t\).
The relative boundary of \(f\) is null and the length change
is bounded by \(|t|\,|w\cdot\xi|\) on a bounded region.
Dominated convergence gives
\begin{equation}\label{eq:rotation}
  \vol(P(t))=\nu-t\int_f w\cdot(y-c_f)\,dV_3(y)+o(|t|).
\end{equation}
The matrix \(Z(t)=\sum_i a_i(t)b_i^T\) has columns in
\(\Pi P(t)\) and is \(I_4+O(|t|)\).
Every facet plane still passes through \(c_i\). Using
\eqref{eq:balance} and \(c_i=x_0+(\nu/2)s_i\), we get
\[
   4\vol(P(t))=\sum_i a_i(t)\cdot c_i
              =\nu\tr Z(t).
\]
For \(\delta(t)=\vol(P(t))/\nu-1=O(|t|)\), the determinant
expansion and maximality give
\[
  1+4\delta(t)+O(t^2)=\det Z(t)
    \le(1+\delta(t))^3=1+3\delta(t)+O(t^2).
\]
Hence \(\delta(t)\le C't^2\) for both signs of small \(t\).
Equation~\eqref{eq:rotation} forces the first moment there
to vanish for every \(w\perp n\). The facet centroid and \(c_f\)
both lie in the plane, so they coincide.

Translating by \(-x_0\) and dilating by \(2/\nu\) gives a
member of \(\mathcal C\) with volume \(16/\nu^3=16F_4(P)\).
Conversely, for \(Q\in\mathcal C\) let \(s_i\) be its
facet centroids. Equation~\eqref{eq:balance} and balance give
\((\vol(Q)/2)e_j=\sum_{i:s_{ij}=1}a_i\in\Pi Q\).
Taking the determinant of these columns yields
\begin{equation}\label{eq:cube}
  \vol(Q)\le16F_4(Q).
\end{equation}
This proves the cube-centroid equality and attainment in
\eqref{eq:global}. Lemma~\ref{lem:affine} gives the first
equality in \eqref{eq:global}, and applying both directions
of Lemma~\ref{lem:slack} to the extremal comparison gives the
last equality with binary attainment at \(m\le14\).

Theorem~\ref{thm:sharp} and \eqref{eq:cube} give the volume
bound of \(512\) in \(\mathcal C\) with at most six facets,
strictly for six facets. For attainment, take the simplex
\(Q_0=8C_0 T-5\one\), whose volume is \(8^4\cdot 3/24=512\).
Averaging the four retained vertices gives facet centroids
\(\one\) and \(2e_i-\one\), for the facets omitting
\(-5\one\) and \(8C_0e_i-5\one\), respectively.
Since \(C_0^{-1}=-I_4+J_4/3\), the outward normals are
positive multiples of \(\one\) and \(3e_i-\one\), respectively.
The listed centroids maximize the corresponding linear forms over
the cube, so the cube is contained in all five facet halfspaces.
Thus \(Q_0\in\mathcal C\). The equivalence in the final sentence
of Theorem~\ref{thm:global} now follows from \eqref{eq:global}.

\section*{Data and code availability}
The supplementary archive \texttt{supplement.zip} accompanying this preprint contains the exact-arithmetic verification programs, data certificates, and reproduction instructions.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}